\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype,enumitem,mathtools}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}

\setlist{topsep=4pt,itemsep=2pt,parsep=0pt}
\renewcommand{\arraystretch}{1.12}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\C}{\mathbb{C}}

\newcommand{\Li}{\operatorname{Li}}
\newcommand{\sm}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\numberwithin{table}{section}

\hypersetup{pdftitle={A two-term Rogers dilogarithm identity over a quintic field},pdfauthor={Cetin Hakimoglu-Brown}}

\begin{document}

\title{A two-term Rogers dilogarithm identity\\ over a quintic field}
\author{Cetin Hakimoglu-Brown\thanks{Independent researcher. Email: \texttt{mathemails@proton.me}}}
\date{January 1, 2027}
\maketitle

\begin{abstract}
A two-term identity for the Rogers dilogarithm $L$ is a relation $L(z_0)+m\,L(z_1)=c\,\pi^2$ with algebraic numbers $z_0,z_1\in(0,1)$, a rational number $c$ and a weight $m\ge1$. Beyond cubic fields the known identities have $m=1$. We prove a new identity with $m=2$ and $c=1/6$ whose arguments are multiplicatively independent units of the quintic field of smallest discriminant. It is a special value of a four-term functional equation in one variable, which is derived from three five-term relations and which also gives Lewin's cubic identity. We compare the identity with the known ones and describe the field and the arguments.
\end{abstract}

{\small\noindent\textbf{2020 Mathematics Subject Classification.} Primary 11G55; Secondary 33B30, 11R21, 11R27.\par
\par}

\section{Introduction}\label{sec:intro}

The Rogers dilogarithm is
\[
L(x)=\Li_2(x)+\tfrac12\log x\,\log(1-x)\quad(0<x<1),\qquad L(0)=0,\quad L(1)=\frac{\pi^2}6 .
\]
It satisfies the reflection formula and the five-term relation
\begin{gather}
L(x)+L(1-x)=\frac{\pi^2}6,\label{eq:refl}\\
L(a)+L(b)=L(ab)+L\Bigl(\frac{a(1-b)}{1-ab}\Bigr)+L\Bigl(\frac{b(1-a)}{1-ab}\Bigr)\qquad(0<a,b<1).\label{eq:five}
\end{gather}
Relations $\sum_in_iL(x_i)\in\Q\pi^2$ between values at algebraic numbers are obtained from \eqref{eq:refl} and \eqref{eq:five}; see \cite{Ki,Le81,Z}. Although any number of them can be produced by substituting into \eqref{eq:five}, relations with few terms are rare. By a \emph{two-term identity} we mean a relation
\[
L(z_0)+m\,L(z_1)=c\,\pi^2,\qquad z_0,z_1\in(0,1)\ \text{algebraic},\quad m,c\in\Q,\quad m\ge1,
\]
in which $z_0\notin\{z_1,1-z_1\}$. We call $m$ its \emph{weight} and $\Q(z_0,z_1)$ its \emph{field}. Exchanging the two terms replaces $m$ by $1/m$, so $m\ge1$ is a normalisation; in all known examples $m$ is an integer. We are interested in identities whose two terms are not separately known to be rational multiples of $\pi^2$.

Over $\Q$ and over real quadratic fields such identities are classical. Over cubic fields there are Lewin's identity \cite{Le82}
\begin{equation}\label{eq:lewin}
2L(\rho)+L(\rho^2)=\frac{\pi^2}3,\qquad \rho^3+\rho^2=1,\quad\rho=0.75487\ldots,
\end{equation}
whose field has one real place, and identities over totally real cubic fields such as $\Q(\zeta_7)^+$ and $\Q(\zeta_9)^+$ \cite{Ki,Lo,Wa}; two-term identities over cubic fields are the subject of \cite{HBS}. In degrees four and six the known examples, which come from conformal field theory and from Nahm's conjecture \cite{By,Z}, all have weight $m=1$; they are listed in Section~\ref{sec:lit}.

This paper began with the question whether a weight $m>1$ occurs beyond degree three. It does.

\begin{theorem}\label{thm:main}
The polynomial
\[
f(T)=T^5-2T^4+3T^3-3T^2+3T-1
\]
is irreducible and has exactly one real root $t=0.48007\ldots$ Put
\[
x=\frac{t}{1+t^2}=0.39015\ldots,\qquad z=\frac{t^3}{1-t+t^2}=0.14744\ldots
\]
Then
\begin{equation}\label{eq:main}
2L(x)+L(z)=\frac{\pi^2}6 .
\end{equation}
The field $K=\Q(t)=\Q(x)=\Q(z)$ has degree five, discriminant $1609$, one real place and Galois group $S_5$; it is the quintic field of smallest discriminant. The numbers $x$, $1-x$, $z$ and $1-z$ are units of $K$, and $x$ and $z$ are multiplicatively independent.
\end{theorem}

In the notation above, $(z_0,z_1)=(z,x)$ and $m=2$. The minimal polynomials of $x$ and $z$ are $Y^5+2Y^4+Y^3-7Y^2+5Y-1$ and $Y^5-5Y^4+14Y^3-17Y^2+9Y-1$, and $z=x^2(1-2x)/(1-x)^3$. We have not found \eqref{eq:main} in the earlier literature. It is a special value of a functional equation.

\begin{theorem}\label{thm:fe}
For $0<t<1$,
\begin{equation}\label{eq:fe}
2L\Bigl(\frac{t}{1+t^2}\Bigr)+L\Bigl(\frac{t^3}{1-t+t^2}\Bigr)-L\bigl(t(1-t+t^2)\bigr)+L\Bigl(\frac{(1-t)^2}{1-t+t^2}\Bigr)=\frac{\pi^2}6 .
\end{equation}
It is a combination of three five-term relations and reflections. If $f(t)=0$, the last two arguments are equal and \eqref{eq:fe} is \eqref{eq:main}. If $t=\rho^2$ with $\rho$ as in \eqref{eq:lewin}, the first and third arguments are both $\rho^3$, the second and fourth are both $\rho^5$, and \eqref{eq:fe} becomes $L(\rho^3)+2L(\rho^5)=\pi^2/6$, which is \eqref{eq:lewin} after reflection.
\end{theorem}

Section~\ref{sec:lit} compares \eqref{eq:main} with the known two-term identities. Section~\ref{sec:deriv} derives the functional equation and the identity from three five-term relations, and Section~\ref{sec:prop} describes the field and the arguments and completes the proof of Theorem~\ref{thm:main}.

\section{Comparison with the literature}\label{sec:lit}

\emph{Weights.} Two-term identities with $m>1$ were known over $\Q$, over real quadratic fields and over cubic fields. Lewin's identity \eqref{eq:lewin} has $m=2$, and \cite{HBS} contains identities with larger $m$ over totally real cubic fields. In the identities of \cite{HBS} with $m>1$ the argument $z_0$ is a monomial $\pm z_1^a(1-z_1)^b$ in $z_1$ and $1-z_1$, with integers $a,b$; we call such a pair \emph{nested}. The pair $(z,x)$ of Theorem~\ref{thm:main} is not nested (Proposition~\ref{prop:nested}), although \eqref{eq:main} can be put in nested form at the cost of a third term (Remark~\ref{rem:forms}).

\emph{Degrees four and six.} The known two-term identities over fields of degree four and six come from conformal field theory and from Nahm's conjecture: their arguments $(x_1,x_2)\in(0,1)^2$ solve the equations $1-x_i=x_1^{A_{i1}}x_2^{A_{i2}}$ ($i=1,2$) for certain symmetric matrices $A$. Bytsko \cite{By} lists five such identities over quartic fields and one over a sextic field, which he attributes to Terhoeven, and Zagier's list of matrices for Nahm's conjecture \cite[Chapter~II, \S3]{Z} contains the sextic example and six quartic ones, four of them in common with Bytsko's; according to \cite{Z}, all of these matrices but one occur already in a computer search in Terhoeven's thesis of 1995. They are listed in Table~\ref{tab:known}, and all of them have $m=1$. Bytsko proves those of the first and third rows, shows that those of the second and sixth rows are equivalent to the identity $L(y)-L(y^3)=\pi^2/30$ of Gordon and McIntosh \cite{GM}, which is the sixth row after reflection, and leaves those of the last two rows unproved.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{rlllrl}
\toprule
$d$&$A$&$x$&$y$&$\dfrac{L(x)+L(y)}{\pi^2}$\rule[-8pt]{0pt}{10pt}&source\\
\midrule
$-400$&$\sm4111$&$0.786151$&$0.559863$&$13/60$&\cite[(3.16)]{By}, \cite{Z}\\
$-275$&$\sm{5/2}222$&$0.751274$&$0.713039^{*}$&$7/30$&\cite[(3.20)]{By}, \cite{Z}\\
$-475$&$\sm8554$&$0.884829$&$0.789394$&$4/15$&\cite[(3.31)]{By}, \cite{Z}\\
$-400$&$\sm{11}998$&$0.905877$&$0.867834^{*}$&$17/60$&\cite{Z}\\
$-275$&$\sm{24}{19}{19}{16}$&$0.949107$&$0.913238$&$3/10$&\cite{Z}\\
$-275$&$\sm033{-8}$&$0.348826$&$0.866760^{*}$&$1/5$&\cite[(3.37)]{By}, \cite{GM}\\
$-448$&$\sm8332$&$0.883204$&$0.680740$&$1/4$&\cite[(3.27)]{By}, \cite{Z}\\
$31213$&$\sm{8/3}{1/3}{1/3}{2/3}$&$0.700221$&$0.466143$&$4/21$&\cite[(3.34)]{By}, \cite{Z}\\
\bottomrule
\end{tabular}
\caption{The two-term identities over fields of degree four and six in \cite{By} and \cite{Z}. Here $d$ is the discriminant of the field $\Q(x)$, and $1-x=x^{A_{11}}y^{A_{12}}$, $1-y=x^{A_{21}}y^{A_{22}}$. In \cite{By} the equations are written for the complementary pair $(1-x,1-y)$ and the matrix $\frac12A$; in the sixth row for the pair $(x,y)$ and the matrix $\frac12A^{-1}$.}\label{tab:known}
\end{table}

In every row of the table the field $\Q(x)$ is a quadratic extension of a totally real field, $\Q(\sqrt5)$ or $\Q(\sqrt2)$ in the first seven rows and $\Q(\zeta_7)^+$ in the last, and if $\sigma$ denotes its nontrivial automorphism over that field, then $y=1/(1-\sigma(x))$, or $y=1-1/\sigma(x)$ in the rows marked~$^*$. So in the known identities the second argument is obtained from the first by an automorphism of the field. The field $K$ has no automorphism other than the identity, because $f$ has only one real root.

Let $D(w)=\operatorname{Im}\Li_2(w)+\arg(1-w)\log|w|$ be the Bloch--Wigner dilogarithm, which satisfies $D(1-w)=D(1/w)=D(\bar w)=-D(w)$ \cite[Chapter~I, \S3]{Z}. At a complex embedding $\tau$ of $\Q(x)$ complex conjugation is $\tau\mapsto\tau\sigma$, and it follows that $D(\tau x)+D(\tau y)=0$ in every row of the table. The corresponding relation for \eqref{eq:main} is \eqref{eq:mainD} in Remark~\ref{rem:D}; it holds at both complex places of $K$ without such a symmetry.

\emph{The functional equation.} By Theorem~\ref{thm:fe} the functional equation \eqref{eq:fe} gives Lewin's identity as well as \eqref{eq:main}, and by Remark~\ref{rem:forms} it turns an identity of Watson \cite{Wa} into the sextic identity of the table.

\begin{remark}[A search]\label{rem:search}
All arguments in Table~\ref{tab:known} and in \eqref{eq:main} are \emph{exceptional units}, that is, units $\eta$ such that $1-\eta$ is also a unit. We searched for further two-term identities between exceptional units with PARI/GP \cite{PARI}. The units of $K$ are the numbers $\pm r^au^b$, where $r$ and $u$ are the units of Section~\ref{sec:prop}. Among those with $|a|,|b|\le60$ there are $78$ exceptional units, and up to the substitutions $\eta\mapsto1-\eta$ and $\eta\mapsto1/\eta$ the identity \eqref{eq:main} is the only two-term identity between them. We also took the monic polynomials of degree four and five with constant term $\pm1$ and value $\pm1$ at $1$ whose other coefficients, apart from that of $X$, are at most $12$ in absolute value in degree four and at most $5$ in degree five. They generate $4{,}080$ fields with a real place. The only two-term identities found between exceptional units of these fields are the seven quartic ones of Table~\ref{tab:known} and \eqref{eq:main}. The search is numerical and finite: it covers units with bounded exponents and tests them to $35$ digits.
\end{remark}

\section{Derivation}\label{sec:deriv}

For $0<t<1$ put
\[
q=1-t,\qquad u=1-t+t^2,\qquad w=\frac1{1+t^2},\qquad s=\frac qu,\qquad x=\frac t{1+t^2},\qquad z=\frac{t^3}u .
\]
All six lie in $(0,1)$: indeed $u\in[\frac34,1)$, $q<u$ because $u-q=t^2$, and $t^3<u$ because $u-t^3=(1-t)(1+t^2)$.

\begin{lemma}\label{lem:rows}
For the pairs $(a,b)=(x,t)$, $(u,s)$ and $(w,t)$ the three arguments on the right of \eqref{eq:five} are
\[
\begin{array}{c@{\qquad}ccc}
(a,b)&ab&\dfrac{a(1-b)}{1-ab}&\dfrac{b(1-a)}{1-ab}\\[7pt]\hline
(x,t)\rule{0pt}{13pt}&1-w&1-u&tu\\
(u,s)&q&t&q^2/u\\
(w,t)&x&s&z
\end{array}
\]
\end{lemma}
\begin{proof}
For $(x,t)$: $ab=t^2/(1+t^2)=1-w$ and $1-ab=w$, so the other two arguments are $x(1-t)/w=t(1-t)=1-u$ and $t(1-x)/w=t(1+t^2-t)=tu$. For $(u,s)$: $ab=q$ and $1-ab=t$, so they are $u(1-s)/t=(u-q)/t=t$ and $s(1-u)/t=s\,q=q^2/u$. For $(w,t)$: $ab=x$ and $1-ab=uw$, so they are $w(1-t)/(uw)=s$ and $t(1-w)/(uw)=t^3/u=z$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fe}]
By Lemma~\ref{lem:rows} and \eqref{eq:five},
\begin{align*}
L(x)+L(t)&=L(1-w)+L(1-u)+L(tu),\\
L(u)+L(s)&=L(q)+L(t)+L(q^2/u),\\
L(w)+L(t)&=L(x)+L(s)+L(z).
\end{align*}
Subtract the second and third equations from the first. The terms $L(s)$ cancel, and
\[
2L(x)+L(z)=\bigl(L(w)+L(1-w)\bigr)+\bigl(L(u)+L(1-u)\bigr)-\bigl(L(q)+L(t)\bigr)+L(tu)-L(q^2/u).
\]
By \eqref{eq:refl} the three brackets contribute $\pi^2/6$, which is \eqref{eq:fe}.

As polynomials in $t$ we have $tu^2-q^2=f(t)$. So $f(t)=0$ means $tu=q^2/u$, and then the last two terms of \eqref{eq:fe} cancel, which gives \eqref{eq:main}.

Let $\rho^3+\rho^2=1$ and $t=\rho^2$. Then $1-\rho^2=\rho^3$, and also $1-\rho=\rho^5$ and $1-\rho^2+\rho^4=\rho$, as one checks by reducing modulo $\rho^3+\rho^2-1$. Hence $q=\rho^3$, $u=\rho$ and $1+t^2=\rho^{-1}$, so that
\[
\frac t{1+t^2}=tu=\rho^3,\qquad\frac{t^3}u=\frac{q^2}u=\rho^5 .
\]
Equation \eqref{eq:fe} becomes $L(\rho^3)+2L(\rho^5)=\pi^2/6$, and $L(\rho^3)=\pi^2/6-L(\rho^2)$, $L(\rho^5)=\pi^2/6-L(\rho)$ give \eqref{eq:lewin}.
\end{proof}

\begin{remark}\label{rem:forms}
Put $\varrho=t/u$, so that $\varrho/(1+\varrho)=t/(1+t^2)$. The case $a=b$ of \eqref{eq:five} is the duplication formula $2L(a)=L(a^2)+2L(a/(1+a))$. For $a=\varrho$ it turns \eqref{eq:fe} into
\[
L(\varrho)-L(\varrho^2)=L(tu)-L\Bigl(\frac{t^3}u\Bigr)\qquad(0<t<1).
\]
If $f(t)=0$, then $tu=1-\varrho$ and $t^3/u=\varrho^2(1-\varrho)$, and $\varrho=0.63976\ldots$ is the real root of $Y^5-2Y^4+3Y^2-1$. So \eqref{eq:main} is equivalent to
\[
2L(\varrho)-L(\varrho^2)+L\bigl(\varrho^2(1-\varrho)\bigr)=\frac{\pi^2}6 ,
\]
a relation with three terms in which every argument is a monomial in $\varrho$ and $1-\varrho$. If instead $\varrho=\frac12\sec\frac{2\pi}7$, then $L(\varrho)-L(\varrho^2)=\pi^2/42$ by an identity of Watson \cite{Wa}, and the first display becomes the sextic identity in the last row of Table~\ref{tab:known}, with $(x,y)=(1-t^3/u,\,tu)$ and $t=0.61140\ldots$
\end{remark}

\section{Properties}\label{sec:prop}

\begin{lemma}\label{lem:f}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $f(t)=tu^2-q^2$ and $uq(1+t^2)-t=-f(t)$ as polynomials in $t$.
\item $f$ is irreducible over $\Q$, its discriminant is the prime $1609$, and it has exactly one real root, which lies in $(0,1)$.
\item The field $K=\Q[T]/(f)$ has discriminant $1609$, signature $(1,2)$ and Galois group $S_5$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) is an expansion. (b) Modulo $2$, $f$ has no root and leaves the remainder $T$ on division by $T^2+T+1$, the only irreducible quadratic, so it is irreducible. The discriminant is computed. We have $f'(t)=u(5t^2-3t+1)+2(1-t)$. On $(0,1)$ all terms are positive, and $f(0)=-1$, $f(1)=1$, so there is one root there. For $t\ge1$ we have $u(5t^2-3t+1)\ge5t^2-3t+1>2(t-1)$, so $f$ increases from $f(1)=1$; for $t<0$ every term of $f(t)$ is negative. (c) Since the discriminant of $f$ is squarefree, it is the discriminant of $K$, and the signature follows from (b). The discriminant is not a square, so the Galois group is not contained in $A_5$; modulo $7$, $f$ is the product of irreducible factors of degrees $2$ and $3$, so the group contains an element of cycle type $(2,3)$ and is not the Frobenius group of order $20$. The only remaining transitive subgroup of $S_5$ is $S_5$.
\end{proof}

That $1609$ is the smallest absolute discriminant of a quintic field is due to Hunter \cite{Hu}. In \cite{LMFDB} $K$ is the field \texttt{5.1.1609.1}.

From now on $t$ is the real root of $f$, and $q,u,x,z$ are the corresponding numbers. Put
\[
r=\frac qu=0.69287\ldots,\qquad u=0.75039\ldots
\]
\begin{lemma}\label{lem:units}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $t$, $q$, $u$ and $1+t^2$ are units of $K$, and $r^2=t$, $q=ru$, $1+t^2=r/u^2$.
\item $x=ru^2$, $1-x=r^{-1}u^3$, $z=r^6u^{-1}$ and $1-z=r^2u^{-2}$.
\item The units $r$ and $u$ are multiplicatively independent.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The norms of $t$ and $q$ are $\pm f(0)$ and $\pm f(1)$. The norms of $1+t^2$ and $u$ are, up to sign, the resultants of $f$ with $T^2+1$ and $T^2-T+1$; since $f(i)=i$ and $f(\omega)=\omega$ for $\omega^2-\omega+1=0$, both resultants are $1$. By Lemma~\ref{lem:f}(a), $tu^2=q^2$, so $r^2=t$, and $uq(1+t^2)=t$, so $1+t^2=t/(uq)=r/u^2$.

(b) For every $t$ we have $1-x=u/(1+t^2)$ and $1-z=q(1+t^2)/u$. Substituting (a) gives the four formulas.

(c) By (b) it suffices to show that $x$ and $1-x$ are multiplicatively independent. Otherwise, since $0<x<1-x<1$, there are integers $0<k<n$ with $(1-x)^{2n}=x^{2k}$. The trace of $x$ is $-2$, by its minimal polynomial, and $x>0$, so some conjugate $x'$ has negative real part. Then $|1-x'|>\max(1,|x'|)$, so $|1-x'|^{n}>|x'|^{k}$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The statements about $f$ and $K$ are Lemma~\ref{lem:f}, and \eqref{eq:main} is the case $f(t)=0$ of Theorem~\ref{thm:fe}. The numbers $x$ and $z$ generate $K$ because $K$ has prime degree and neither is rational: a rational value of $x$ or $z$ would give an equation of degree at most three for $t$. By Lemma~\ref{lem:units}, $x$, $1-x$, $z$ and $1-z$ are units, and in the basis $(r,u)$ their exponent vectors are $(1,2)$, $(-1,3)$, $(6,-1)$ and $(2,-2)$. The vectors of $x$ and $z$ have determinant $-13$, so $x$ and $z$ are multiplicatively independent.
\end{proof}

\begin{proposition}\label{prop:nested}
We have $x(1-x)=u^5$,
\[
z^5=x^{17}(1-x)^{-13}\qquad\text{and}\qquad x^{10}=z^{6}(1-z)^{-13}.
\]
There are no integers $a,b$ with $z=\pm x^a(1-x)^b$ or with $x=\pm z^a(1-z)^b$.
\end{proposition}
\begin{proof}
The three relations follow from the exponent vectors: $(1,2)+(-1,3)=(0,5)$, $5\,(6,-1)=17\,(1,2)-13\,(-1,3)$ and $10\,(1,2)=6\,(6,-1)-13\,(2,-2)$. Since $r$ and $u$ are independent and the roots of unity of $K$ are $\pm1$, an equation $z=\pm x^a(1-x)^b$ would give $(6,-1)=a(1,2)+b(-1,3)$, whose only solution is $(a,b)=(\frac{17}5,-\frac{13}5)$. In the same way $x=\pm z^a(1-z)^b$ would give $(a,b)=(\frac35,-\frac{13}{10})$.
\end{proof}

\begin{remark}\label{rem:pisot}
The number $1/r=1.44326\ldots$ is the third smallest Pisot number, a root of $Y^5-Y^4-Y^3+Y^2-1$, and $1/\rho=1.32471\ldots$ in \eqref{eq:lewin} is the smallest \cite{DP}. Both identities come from \eqref{eq:fe}.
\end{remark}

\begin{remark}\label{rem:D}
The Bloch--Wigner dilogarithm $D$ of Section~\ref{sec:lit} satisfies the five-term relation \cite[Chapter~I, \S3]{Z}, and for the root $t$ of $f$ the arguments in the three relations of Lemma~\ref{lem:rows} are elements of $K$. So the computation in the proof of Theorem~\ref{thm:fe}, with $D\circ\sigma$ in place of $L$ and $0$ in place of $\pi^2/6$, gives
\begin{equation}\label{eq:mainD}
2D(\sigma x)+D(\sigma z)=0\qquad\text{for every embedding }\sigma\colon K\to\C .
\end{equation}
Numerically $D(\sigma x)=\mp0.42514\ldots$ and $\mp0.35324\ldots$ at the two pairs of complex embeddings. Moreover, in $\Lambda^2(K^\times)\otimes\Q$ we have $x\wedge(1-x)=5\,(r\wedge u)$ and $z\wedge(1-z)=-10\,(r\wedge u)$ by Lemma~\ref{lem:units}, so that $2\,x\wedge(1-x)+z\wedge(1-z)=0$. Together with \eqref{eq:mainD} this says that $2[x]+[z]$ is a torsion element of the Bloch group of $K$ \cite[Chapter~I, \S5 and Chapter~II, \S2B]{Z}.
\end{remark}

\section*{Author contributions and use of AI tools}
The author posed the question that led to this paper: whether an array of five-term relations that collapses to a two-term identity of weight $m>1$ forces a cubic field. The identity \eqref{eq:main} and the functional equation \eqref{eq:fe} with its three five-term relations were found with OpenAI's ChatGPT. Anthropic's Claude verified them, found the specialisation to Lewin's identity and the observations of Section~\ref{sec:lit}, carried out the search, and prepared the manuscript under the author's direction. No AI system is an author of this paper. The author takes responsibility for its claims.

{\raggedright
}
\end{document}